\documentclass[10pt,a4paper,leqno]{amsart}
\ifdefined\pdfoutput\pdfoutput=1\fi
\usepackage[T1]{fontenc}
\IfFileExists{lmodern.sty}{\usepackage{lmodern}}{}
\usepackage[a4paper,margin=26mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{booktabs,tabularx,array}
\usepackage{xcolor,graphicx,tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage{enumitem}
\usepackage{placeins}
\usepackage{caption}
\definecolor{Ink}{HTML}{22364B}
\definecolor{Blue}{HTML}{285D8F}
\definecolor{Teal}{HTML}{007D79}
\definecolor{Rust}{HTML}{A64836}
\definecolor{PaleBlue}{HTML}{EDF3F8}
\definecolor{PaleTeal}{HTML}{EAF5F2}
\definecolor{PaleRust}{HTML}{F9EEE9}
\definecolor{Ochre}{HTML}{A5752E}
\definecolor{PaleOchre}{HTML}{F7F0E4}
\usepackage[pdfusetitle,colorlinks=true,linkcolor=Blue,citecolor=Blue,urlcolor=Blue,bookmarksnumbered=true]{hyperref}
\hypersetup{pdfauthor={Eren Ercan},pdfsubject={Mathematics; eren321@gmail.com}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\newtheorem{question}[theorem]{Question}

\theoremstyle{plain}

\theoremstyle{remark}
\numberwithin{equation}{section}
\setlist{itemsep=3pt,topsep=5pt}

\tikzset{>=Latex, every node/.style={font=\small}, map/.style={->,thick,Blue}, block/.style={draw=Blue,rounded corners=2pt,fill=PaleBlue,inner sep=5pt,align=center}, note/.style={align=left,font=\footnotesize}, edge/.style={thick,Blue}}
\allowdisplaybreaks[1]
\DeclareMathOperator{\Tr}{Tr}

\newcommand{\E}{\mathbb E}

\newcommand{\prf}[1]{\phantomsection\label{pr:#1}}
\newcommand{\linkpf}[1]{\hyperref[#1]{\ref*{#1}}\enspace\hyperref[pr:#1]{p.~\pageref*{pr:#1}}}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{29 December 2026}
\title[Entropy on the multislice]{The complete pair entropy profile on multislices and their products}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={The complete pair entropy profile on multislices and their products}}
\begin{document}
\begin{abstract}
For words with prescribed colour multiplicities we determine the least sum of two-site conditional trace entropies at every prescribed input entropy, allowing arbitrary quantum side information. For $k$ colours one needs only $k$ points. The $j$th point identifies the $j$ most frequent colours and keeps the others distinct. The lower convex envelope gives the full profile, also for states of unit trace at each word. At each vertex the least dimension of a unit-trace register is the exponential of its information. For independent multislices with arbitrary rates the profiles combine by infimal convolution, even for a single shared quantum register. In particular the sharp scalar factorization constant of Bristiel, Caputo and Li holds in all matrix sizes. We lift the binary induction of Bristiel and Caputo using a single testing measure for every bias of a pair of matrices.
\end{abstract}
\maketitle
\tableofcontents
\medskip
\noindent\begingroup\small\setlength{\tabcolsep}{4pt}%
\begin{tabularx}{\linewidth}{@{}p{.27\linewidth}Xl@{}}\toprule
Hypotheses & Conclusion & Result, proof\\\midrule
Any colour multiplicities & Full lower boundary with finite matrix tests and equality examples. & \linkpf{profile}\\
Two colours & Sharp comparison for two matrix values at all biases. & \linkpf{binary}\\
Uniform binary words & Sharp complete two-site factorization. & \linkpf{two}\\
Sorted multiplicities & Only the initial segments of the ordering are needed. & \linkpf{prefix}\\
Products and unit traces & Sharp joint profile for all positive rates. & \linkpf{prod}\\
Unit-trace registers & Minimum dimension at each vertex. & \ref{dimension}\\
\bottomrule
\end{tabularx}\endgroup
\par\medskip

\section{The profile}
Let $\mu$ be uniform on the words with $a_i>0$ occurrences of colour $i$, $1\le i\le k$, $n=\sum a_i$. For a partition $\mathcal P$ of the colours put
\[
 r_B=\sum_{i\in B}a_i,\qquad
 L_{\mathcal P}=\log\frac{n!}{\prod_B r_B!},\qquad
 d_{\mathcal P}=\sum_{\{B,C\}\subset\mathcal P}r_Br_C .
\]
Use subscript $0$ for the singleton partition. For $F$ positive semidefinite with $\Tr M=1$, $M=\E_\mu F$, let
\[
 D=\E_\mu\Tr F\log F-\Tr M\log M,\qquad
 Q=\sum_{i<j}\E_\mu J(F(X),F(X^{ij})),
\]
where $X^{ij}$ interchanges positions $i,j$, $\Phi(A)=\Tr A\log A$, and $J(A,B)=(\Phi(A)+\Phi(B))/2-\Phi((A+B)/2)$. Zero eigenvalues contribute zero. Each term is the entropy lost upon averaging over one pair of positions.

\begin{theorem}\label{profile}
For $0\le D\le L_0$ the least $Q$ over all finite matrix sizes equals
\[
 \min\left\{(\log2)\sum_{\mathcal P} t_{\mathcal P}d_{\mathcal P}:
   t_{\mathcal P}\ge0,\quad\sum t_{\mathcal P}=1,\quad
                         \sum t_{\mathcal P}L_{\mathcal P}=D\right\}.
\]
Diagonal matrices of size at most two attain the minimum. Thus the best constant in $Q\ge\kappa D$ in every size is
$\kappa=(\log2)\min_{L_{\mathcal P}>0}d_{\mathcal P}/L_{\mathcal P}$ when $k\ge2$.
\end{theorem}

Bristiel and Caputo \cite{bc} proved the scalar binary and permutation constants and proposed the general scalar formula. Li \cite{li} proved it by merging colours in increasing order of energy per pair. We use his order, keeping the size of every increment as well as its sign. The upper bound on each normalized energy makes the resulting coefficients a probability distribution. The binary input to the argument needs to hold for noncommuting matrices.

Use a classical word $T$ and a quantum register $Z$ with unnormalized blocks $A_t=\mu(t)F(t)$. Write
\[
 H(T\mid Z)=\Phi(M)-\sum_t\Phi(A_t).
\]
Thus $D=L_0-H(T\mid Z)$. We use the chain rule, obtained by inserting the intermediate sums, and the fact that further conditioning on a classical variable can only decrease conditional entropy, by joint convexity of relative entropy. Conditional entropy lies between zero and classical entropy. The lower bound follows from $M\succeq A_t$ and operator monotonicity of the logarithm, the upper bound by discarding $Z$. Both statements apply after classical conditioning. In particular
\begin{equation}\label{loss}
 Q=d_0\log2-\sum_{i<j}H(T\mid T_{\widehat{i,j}},Z).
\end{equation}
Indeed with the other letters given, different letters give a binary uniform reference and equal letters give a singleton. Each word has $d_0$ unequal pairs.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=2.65cm,y=.46cm]
\draw[->] (0,0)--(4.15,0) node[right] {$D/\log 2$};
\draw[->] (0,0)--(0,10.6) node[above] {$Q/\log 2$};
\draw[gray,dashed] (0,0)--(2.585,8)--(3.585,9);
\draw[very thick,Teal] (0,0)--(1,1)--(3.585,9);
\foreach \x/\y in {0/0,1/1,2.585/8,3.585/9}{\fill[Blue] (\x,\y) circle (2.2pt);}
\node[below] at (0,0){$0$};
\node[right] at (1,1){$(1,1)$};
\node[above left] at (2.585,8){$(\log_2 6,8)$};
\node[above] at (3.585,9){$(\log_2 12,9)$};
\node[text=Teal,align=left] at (.85,4.4){minimum\\at fixed $D$};
\draw[->,Teal] (1.35,4.15)--(1.97,4.05);
\end{tikzpicture}
\caption{Binary slices with counts $(1,1)$ and $(2,2)$, at rates $1$ and $2$. Their full tests cost $1$ and $2\cdot4$ in units of $\log 2$. The four points correspond to observing neither word, either word or both. The two lower segments use the smaller cost per bit first.}
\end{figure}
\section{Binary comparisons}
For $0\le t\le1$ put $h(t)=-t\log t-(1-t)\log(1-t)$ and
\[
 J_t(U,V)=t\Phi(U)+(1-t)\Phi(V)-\Phi(tU+(1-t)V),
       \qquad \bar J_t=\tfrac12(J_t+J_{1-t}).
\]
These quantities are jointly convex by joint convexity of relative entropy applied to each input against the weighted mean.

\begin{lemma}\label{binary}
For positive semidefinite matrices of any size,
\[
                   \bar J_t(U,V)\le\frac{h(t)}{\log2}J(U,V).
\]
\end{lemma}
\begin{proof}\prf{binary}
We recall the scalar comparison of Bristiel and Caputo \cite[Corollary 2.6]{bc}. By homogeneity take the two numbers to be $1+x,1-x$ with $|x|\le1$. Write
\[
 f(x)=\tfrac12[(1+x)\log(1+x)+(1-x)\log(1-x)]
     =\sum_{j\ge1}\frac{x^{2j}}{2j(2j-1)} .
\]
The left side is $f(x)-f((2t-1)x)$ and $J=f(x)$. Since $f(1)=\log2$, positive association of the two decreasing sequences $x^{2j}$ and $(2t-1)^{2j}$ under the normalized coefficients gives
$f((2t-1)x)\ge f(x)f(2t-1)/\log2$. Use $f(2t-1)=\log2-h(t)$.

Put $M=U+V$. The second distributional derivative of $\Tr(U-pM)_+$ is a positive measure $\lambda$ on $[0,1]$ of mass $\Tr M$ and first moment $\Tr U$, by its slopes and intercepts. Integration twice from the right gives the call function. Hence the traces of both parts of every real linear combination of $U,V$ agree with the integrals of the corresponding parts for $p,1-p$. This includes combinations with equal coefficients. By Frenkel's integral formula \cite[Theorem 6]{fr}, the relative entropy of two nonnegative combinations agrees with the corresponding scalar integral, including affine trace corrections. For interior $t$ use this on $U,V$ against $tU+(1-t)V$ and sum with weights $t,1-t$. This represents $J_t(U,V)$ as the integral of $J_t(p,1-p)$ with the same $\lambda$ for every $t$. Work on the range of $M$ and approximate at zero, or use the support convention directly. Integration proves the claim.
\end{proof}

\begin{theorem}\label{two}
On the slice of $a$ ones and $b$ zeros,
\[
             D\le \frac{\log\binom{a+b}a}{ab\log2}Q .
\]
\end{theorem}
\begin{proof}\prf{two}
We lift the induction of \cite[Section 4.4]{bc}. Put $n=a+b$, $t=a/n$ and $C_{a,b}=\log\binom na/(ab\log2)$, with zero coefficient for a constant slice. For each site $i$ the entropy splits into the expected entropy inside the two fibres of $X_i$ and the entropy of their matrix means. Average over $i$. Induction bounds the first part by
\[
       \frac{(a-1)C_{a-1,b}+(b-1)C_{a,b-1}}{n}\,Q ,
\]
since outside each unequal pair there are $a-1$ ones and $b-1$ zeros. Homogeneity handles the different mean traces in the fibres.

Given $X_i=1$, choose a zero uniformly at $j$ and swap. The result is uniform conditional on $X_i=0$, by permutation symmetry on the other positions. Joint convexity bounds the entropy of the means by the average of $J_t$ on these two tests. After averaging over $i$ the result is
\[
 \frac1{ab}\E_\mu\sum_{i,j}X_i(1-X_j) J_t(F(X),F(X^{ij})).
\]
For each unordered unequal pair the two orientations have equal reference mass. Thus one may use $\bar J_t$ inside the sum, which by Lemma~\ref{binary} gives at most $h(t)Q/(ab\log2)$. Adding the two coefficients gives $C_{a,b}$ by
\[
 \log\binom na=t\log\binom{n-1}{a-1}+
 (1-t)\log\binom{n-1}{a}+h(t).
\]
The induction starts on constant slices.
\end{proof}

\section{Merging colours}
\begin{proof}[Proof of Theorem~\ref{profile}]\prf{profile}
For one colour $D=Q=0$, so suppose $k\ge2$. We detail the extension of Li's merging argument \cite{li}. For current blocks $B,C$ of colours let $W(B,C)$ be the contribution to the original $Q$ from pairs whose letters belong one to each block. Each quantity is additive under unions disjoint from the other block. Moreover
\[
             0\le x(B,C)=W(B,C)/(r_Br_C\log2)\le1 .
\]
Indeed $J(U,V)\le(\log2)\Tr(U+V)/2$ by operator monotonicity, and the pair restriction is invariant under interchange.

At partition $\mathcal P$ let $D_{\mathcal P}$ be the entropy of the conditional mean of $F$ given the word of blocks. Merge $B,C$ to obtain $\mathcal P'$. Given the coarser word, the remaining split is a uniform binary slice. Apply Theorem~\ref{two} to the finer conditional mean on this slice, including the mass factor by homogeneity. Its energy is bounded after averaging by $W(B,C)$ by joint convexity of $J$, since swapping positions bijects the two refinement fibres. The entropy chain rule gives
\[
 D_{\mathcal P}-D_{\mathcal P'}\le
                  x(B,C)(L_{\mathcal P}-L_{\mathcal P'}).
\]
Choose a pair with smallest $x$ at each step. The values $x_j$ are nondecreasing because each new value is a weighted average of two old ones. Number the partitions $0,\ldots,h$ ending with one block. Then
\[
 D\le\sum_{j<h}x_j(L_j-L_{j+1}),\qquad
 Q=(\log2)\sum_{j<h}x_j(d_j-d_{j+1}).
\]
The second identity follows by charging each original colour pair once. Summation by parts gives a convex combination of partition points with first coordinate at least $D$ and second coordinate $Q$. Use $x_j-x_{j-1}$ with $x_{-1}=0$ and put the unused $1-x_{h-1}$ at the origin. Scaling towards the origin if necessary proves the lower bound.

For each partition, the scalar normalized indicator of a single coarsened word has entropy $L_{\mathcal P}$ and energy $d_{\mathcal P}\log2$, by counting the pairs that change the word. Weighted direct sums realize convex combinations. A minimizing combination with one prescribed coordinate and one normalization needs at most two points.
\end{proof}

\begin{corollary}
For all real $u,v$ with $v\ge0$, the maximum of $uD-vQ$ in all matrix dimensions is
$\max_{\mathcal P}(uL_{\mathcal P}-v d_{\mathcal P}\log2)$.
\end{corollary}
\begin{proof}
Apply the lower boundary at fixed $D$ and linearity on its segments.
\end{proof}

\section{Computing the boundary}
\begin{theorem}\label{prefix}
Order the multiplicities $a_1\ge\cdots\ge a_k$. In Theorem~\ref{profile} it suffices to take the $k$ partitions which merge $1,\ldots,j$ into a single block and leave the other colours separate, $1\le j\le k$.
\end{theorem}
\begin{proof}\prf{prefix}
We apply the argument of Li \cite[Corollary 3]{li} at every supporting slope. For $T>0$ maximize $L_{\mathcal P}-T d_{\mathcal P}$. Merging two blocks of sizes $x,y$ changes the objective by
\[
 xy\{T-b(x,y)\},\qquad
 b(x,y)=\frac{1}{xy}\log\binom{x+y}{x}
 =\frac{1}{xy}\sum_{i=1}^{x}\sum_{j=1}^{y}\log\frac{i+j}{i+j-1}.
\]
Telescoping proves the identity. The rectangular average decreases strictly in either side length. In a maximizing partition, splitting off a colour of size $x$ from a composite block leaves a remainder $y>0$ with $T\ge b(x,y)$. An outside block of size $z>x$ would have $b(z,x+y)<b(x,y)$ and could profitably be merged with the composite block. Thus every outside block has size at most the smallest constituent of the composite block. Two composite blocks would each have to be strictly larger than the other. This proves the assertion up to ties, which leave both coordinates unchanged. The two endpoints are included and every lower edge has positive slope since the convex lower boundary starts at zero and all other points have positive coordinates.
\end{proof}

Write $f_j$ for the minimum in Theorem~\ref{profile} on the $j$th factor of a product with the independent uniform law. Write $\ell_j$ for its log cardinality. The entropy $D$ uses the whole word tuple. In $Q$ take pairs within a factor only, multiplying their contribution by its rate $c_j>0$.

\begin{theorem}\label{prod}
For $0\le D\le\sum_j\ell_j$ the minimum for the product is
\[
 \min_{\substack{0\le u_j\le\ell_j\\\sum_j u_j=D}}\sum_j c_j f_j(u_j).
\]
Two diagonal entries suffice. The same minimum holds under the additional constraint $\Tr F(x)=1$ at every tuple, allowing larger finite dimensions. In this case $D$ is the mutual information between the word tuple and the register.
\end{theorem}
\begin{proof}\prf{prod}
Take the successive conditional means $F_j$ of $F$ given the first $j$ factors, starting with $F_0=M$. Then $u_j=\E[\Phi(F_j)-\Phi(F_{j-1})]$ are nonnegative and sum to $D$. Given the preceding factors, divide $F_j$ by $w=\Tr F_{j-1}$. Zero mass gives zero contribution. The conditional entropy increment and energy are each $w$ times the corresponding normalized quantities by homogeneity. Since $\E w=1$, convexity of $f_j$ bounds the average energy below by $f_j(u_j)$ and gives $u_j\le\ell_j$. Joint convexity of $J$ shows that averaging the later factors only decreases each pair energy. This proves the lower bound without any assumption on the register.

For attainment take products of the normalized indicators in the proof of Theorem~\ref{profile}. Entropies add and each pair energy is unchanged by the other factors of mean one. The convex hull of these product points is the sum of the separate convex hulls, by multiplying convex coefficients. Its lower boundary gives the displayed minimum, attained by a direct sum of at most two weighted indicators. Finally take the direct sum of $F(gx)/|G|$ over the product $G$ of the groups permuting sites in each word. Transitivity gives trace one at each tuple and permutation invariance preserves both quantities. The mutual information assertion follows from the entropy formula for the classical-quantum state.
\end{proof}

\begin{corollary}[Least dimension at the vertices]\label{dimension}
At every vertex $(D,Q)$ of the product's lower boundary, the smallest
register dimension under the pointwise trace constraint is $e^D$.
On the segment joining vertices with abscissae $D_1,D_2$,
$e^{D_1}+e^{D_2}$ dimensions suffice.
\end{corollary}
\begin{proof}
A vertex is a sum of partition points, one per factor. Encode the
tuple of coarsened words by mutually orthogonal unit vectors, using
the corresponding rank-one projections for $F$. The code is uniform
on $e^D$ symbols. A swap has cost $\log2$ precisely when its code
changes, so this gives the vertex. Conversely mutual information
with the classical input is the entropy of the mean state minus
the mean of the state entropies, hence at most the logarithm of
the dimension. A weighted direct sum of the endpoint codes realizes
the whole segment.
\end{proof}

\begin{question}
Which edge weights on pairs of positions still allow the whole lower boundary to be attained by scalar tests and their direct sums?
\end{question}

\section*{Acknowledgment}
AI assistance contributed to the mathematical analysis, drafting and revision of this paper.

\end{document}